\documentclass[11pt]{amsart}
\usepackage{amssymb,amsmath,amsthm}
\usepackage[margin=1.05in]{geometry}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{addedremark}{Remark}

\newcommand{\FQ}{\mathrm{FQ}}
\newcommand{\one}{\mathbf{1}}

\title[Connected domination in folded cubes]{Lower bounds for the connected domination number of folded cubes}
\author{Ryosuke Morita}
\address{Independent Researcher}
\email{rmorita.personal@gmail.com}
\urladdr{ORCID: \href{https://orcid.org/0009-0004-1984-8981}{0009-0004-1984-8981}}
\date{January 4, 2027}

\begin{document}

\begin{abstract}
Let $a(n)$ be the connected domination number of the folded $n$-cube (OEIS A404241). Counting
covered vertices gives $a(n)\ge(2^{n-1}-4)/(n-2)$. We improve this for several $n$:
$a(10)\ge67$, $a(11)\ge118$, $a(12)\ge209$, $a(14)\ge695$ and $a(15)\ge1285$, where the counting
bound gives $64$, $114$, $205$, $683$ and $1260$. In particular the folded $10$-cube has no
connected dominating set with $64$ vertices, so that $67\le a(10)\le72$ with the upper bound of Lyle.
The proof compares two estimates for the number of pairs of chosen vertices at distance two. The
eigenvalues of the folded cube are spaced by $4$, which forces many such pairs; an induction on
the dimension shows that a set which covers few vertices more than once has few of them. The
bounds are verified in Lean~4 with Mathlib.
\end{abstract}

\maketitle

\section{Introduction}

Let $Q_n$ be the $n$-dimensional cube on $\{0,1\}^n$, and let $\bar x$ be the point that differs from
$x$ in every coordinate. The \emph{folded $n$-cube} $\FQ_n$ arises from $Q_n$ by identifying $x$ with
$\bar x$ for every $x$. It has $2^{n-1}$ vertices. Equivalently, it is $Q_{n-1}$ together with all edges
$x\bar x$. A set $S$ of vertices of a graph is a \emph{connected dominating set} if every vertex
lies in $S$ or has a neighbour in $S$, and $S$ induces a connected subgraph (so $S\neq\emptyset$). Let $a(n)$ be the
least size of a connected dominating set of $\FQ_n$.

This is the sequence A404241 of the OEIS~\cite{oeis}, contributed by E.~W.~Weisstein in December 2026 with
$a(2),\dots,a(8)=1,1,2,4,8,15,24$ and the comment that $a(9)\ge37$. For $n\ge4$ one has
\begin{equation}\label{eq:old}
  a(n)\ \ge\ \frac{2^{n-1}-4}{n-2},
\end{equation}
which is proved in the work of Lyle (\cite[Theorem~2.1]{lyle1}; in Lean in~\cite{lyle2}); for dominating paths in $Q_n$
the corresponding bound $(2^n-4)/(n-2)$ is due to Blass, Honkala, Karpovsky and
Litsyn~\cite[Theorem~1]{bhkl}. For connected dominating sets of $Q_n$, Dvo\v{r}\'ak, Havel and
Mollard~\cite[Theorem~1(ii)]{dhm} proved $\gamma_c(Q_n)\ge2\lceil(2^{n-1}-2)/(n-2)\rceil$ for $n\ge3$, where $\gamma_c$ is the connected
domination number; see Remark~\ref{rem:halves}. Lyle also gives a connected dominating set with $72$ vertices in $\FQ_{10}$, so the
range known before was $64\le a(10)\le72$.

\begin{theorem}\label{thm:main}
We have
\[
  a(10)\ge67,\quad a(11)\ge118,\quad a(12)\ge209,\quad a(14)\ge695,\quad a(15)\ge1285 .
\]
\end{theorem}

\begin{addedremark}\label{rem:halves}
For even $n\ge6$ the graph $\FQ_n$ is bipartite, and the proof of~\cite[Theorem~1(ii)]{dhm}, which counts the neighbours of the chosen vertices on one side, carries over
from $Q_n$. Let $S$ be a connected dominating set of $\FQ_n$ and $B$ the part of $S$ on one side. One vertex does not dominate $\FQ_n$, so $|S|\ge2$, and since
$S$ is connected and dominating, every vertex of the other side, in $S$ or not, has a neighbour in $B$. Also because $S$ is connected,
the points of $B$ can be ordered so that each one after the first has a common neighbour with an earlier one. Two vertices of $\FQ_n$ with a common neighbour have exactly two
common neighbours if $n\ge5$ (for $n=4$ they have four), so each point after the first adds at most $n-2$ new neighbours. So
$2^{n-2}\le n+(|B|-1)(n-2)$ for each of the two sides, and therefore
\[
  a(n)\ \ge\ 2\left\lceil\frac{2^{n-2}-2}{n-2}\right\rceil\qquad(n\ge6\text{ even}).
\]
For $n=6,8,10,12,14$ this gives $8,22,64,206,684$, which for $n=6,8,12,14$ is one more than \eqref{eq:old} gives after rounding up, and for $n=10$ the same. The bounds of Theorem~\ref{thm:main} for $n=10,12,14$ are larger.
\end{addedremark}

\begin{table}[ht]
\centering
\begin{tabular}{rrrl}
\toprule
$n$ & bound \eqref{eq:old} & this note & known otherwise\\
\midrule
$6$ & $7$ & $8$ & $a(6)=8$\\
$7$ & $12$ & $14$ & $a(7)=15$\\
$8$ & $21$ & $22$ & $a(8)=24$\\
$9$ & $36$ & $36$ & $a(9)\ge37$ \cite{oeis}, $a(9)\le40$ \cite{lyle1}\\
$10$ & $64$ & $\mathbf{67}$ & $a(10)\le72$ \cite{lyle1}\\
$11$ & $114$ & $\mathbf{118}$ & $a(11)\le128$, from $\gamma_c(Q_{10})=128$ \cite{lyle1}\\
$12$ & $205$ & $\mathbf{209}$ & $a(12)\le256$, from $\gamma_c(Q_{11})\le256$ \cite{lyle1}\\
$13$ & $372$ & $372$ & \\
$14$ & $683$ & $\mathbf{695}$ & \\
$15$ & $1260$ & $\mathbf{1285}$ & \\
\bottomrule
\end{tabular}
\medskip
\caption{Lower bounds for $a(n)$. Only the values in bold are new. For $n\le9$ the method gives nothing
beyond what is known.}\label{tab:main}
\end{table}

The upper bounds for $n=11$ and $12$ use that $Q_{n-1}$ is a spanning subgraph of $\FQ_n$, so that
$a(n)\le\gamma_c(Q_{n-1})$. Blass et al.~\cite[Theorem~6]{bhkl} proved that the shortest dominating cycles of $Q_n$ have length $2^n(1+o(1))/n$, so
$\gamma_c(Q_n)\le2^n(1+o(1))/n$; see also Griggs~\cite{griggs}, who proves $\gamma_c(Q_n)\sim2^n/n$. Together with
\eqref{eq:old} this gives $a(n)\sim2^{n-1}/n$. Our bounds do not change the leading term.

Lyle~\cite{lyle2} proved with a SAT solver and a checked LRAT proof that $\FQ_{10}$ has no dominating \emph{cycle} with $64$ vertices, and
stated that the question for arbitrary connected dominating sets with $64$ vertices remained open.
Theorem~\ref{thm:main} answers it: none exists with $64$, $65$ or $66$ vertices. For cycles that work compares
the number of repeated coverings with the number of pairs at distance two, which is also our starting point. The argument with
a quadratic polynomial in the eigenvalues is of a standard type. What we add is
the combination of this lower bound with an upper bound for the number of such pairs in arbitrary sets.

\subsection*{Outline}
Let $S$ be a connected dominating set of size $k$, and let $T\subseteq Q_n$ be its preimage, with $2k$ points.
Every point of $Q_n$ has a neighbour in $T$. Since $|T|\,n$ is not much larger than $2^n$, few points have
several neighbours in $T$. Two points at distance two have two common neighbours, so the number $P(T)$ of
pairs in $T$ at distance two is limited as well. Section~\ref{sec:upper} gives such an upper bound for all
subsets of a cube. On the other hand, the eigenvalues of $\FQ_n$ are $n,n-4,n-8,\dots$, and a quadratic
polynomial that vanishes at two consecutive ones gives a lower bound for $P(T)$
(Section~\ref{sec:spectral}). For the sizes in question the two bounds contradict each other
(Section~\ref{sec:proof}).

\section{Few repeated coverings, few pairs at distance two}\label{sec:upper}

We work in a cube $Q_m$ with $m\ge0$. Two distinct points with a common neighbour are at distance two, and two
points at distance two have exactly two common neighbours. For $T\subseteq Q_m$ let $N(T)$ be the set of
points with a neighbour in $T$. Let $D(T)$ be the graph on $T$ whose edges are the pairs at distance two, $P(T)$ its
number of edges, and $c(T)$ its number of connected components. Put
\[
  X(T)=m|T|-|N(T)|,\qquad r(T)=|T|-c(T),\qquad s(T)=X(T)-2r(T).
\]
So $X(T)=\sum_{z\in N(T)}(d_T(z)-1)$, where $d_T(z)$ is the number of neighbours of $z$ in $T$. In particular
\begin{equation}\label{eq:X}
  X(U)\ \ge\ e(U,W)-|W|\qquad\text{if } W\subseteq N(U),
\end{equation}
where $e(U,W)$ is the number of pairs $(u,w)\in U\times W$ of adjacent points.

\begin{lemma}\label{lem:super}
If $U,W\subseteq Q_m$ are disjoint, then $s(U\cup W)\ge s(U)+s(W)$. Consequently $s\ge0$, and
$s(U)\le s(T)$ for $U\subseteq T$.
\end{lemma}

\begin{proof}
Let $Z=N(U)\cap N(W)$. Then $X(U\cup W)=X(U)+X(W)+|Z|$. The neighbours in $U$ of a point $z\in Z$ are pairwise at distance
two, so they lie in one component of $D(U)$; likewise for $W$. So $z$ determines a pair
consisting of a component of $D(U)$ and a component of $D(W)$. Let $\ell$ be the number of different pairs that
occur. If $u\in U$ and $w\in W$ are at distance two, their common neighbours are in $Z$, so the components of $u$ and $w$ form one of these
pairs; hence $c(U\cup W)\ge c(U)+c(W)-\ell$. Each of the $\ell$ pairs comes from at least two points of $Z$:
if $z$ is adjacent to $u\in U$ and $w\in W$, then $u\ne w$, and both common neighbours of $u$ and $w$ give the same pair. So $|Z|\ge2\ell$, and
\[
  s(U\cup W)\ \ge\ s(U)+s(W)+|Z|-2\ell\ \ge\ s(U)+s(W).
\]
A single point has $s=m-m-0=0$, so $s\ge0$ by induction on the size, and monotonicity follows.
\end{proof}

Let $\mu(M)$ be the largest number of edges of a subgraph of a cube induced on $M$ points. By the edge-isoperimetric
theorem of Harper and others~\cite{harper,hart}, $\mu(M)=\sum_{i<M}b(i)$, where $b(i)$ is the number of ones in the
binary expansion of $i$.

\begin{definition}\label{def:adm}
Let $L\ge0$. A function $f\colon\{0,1,\dots,L\}\to\mathbb{Z}_{\ge0}$ is \emph{admissible} if, whenever all
arguments are in the range,
\begin{enumerate}
\item[(a)] $f(a)+f(b)\le f(a+b)$;
\item[(b)] $f(a)+1\le f(a+2)$;
\item[(c)] $f(u)+e\le f(u+M-2)+1$ for all $M\ge2$ and $0\le e\le\mu(M)$ with $2e+4\le u+3M$.
\end{enumerate}
\end{definition}

\begin{proposition}\label{prop:pairs}
Let $f$ be admissible on $\{0,\dots,L\}$. If $T\subseteq Q_m$ and $s(T)\le L$, then
$P(T)\le r(T)+f(s(T))$.
\end{proposition}

\begin{proof}
We use induction on $m$. For $m=0$ we have $P(T)=0$. Let $T\subseteq Q_{m+1}$, and let $A,B\subseteq Q_m$ be the sets
of points $x$ with $(0,x)\in T$ and $(1,x)\in T$, respectively. Then
\begin{equation}\label{eq:split}
  X(T)=X(A)+X(B)+|A\cap N(B)|+|B\cap N(A)|,\qquad P(T)=P(A)+P(B)+e(A,B).
\end{equation}
For the first equation note that the part of $N(T)$ in the half of $A$ is $N(A)\cup B$, and similarly for the other half.

Call two adjacent pairs $(x,y),(x',y')\in A\times B$ equivalent if $x,x'$ are in the same component of
$D(A)$ and $y,y'$ are in the same component of $D(B)$. Let $1,\dots,J$ be the equivalence classes. Let $e_j$ be the
number of pairs in class $j$, let $A_j\subseteq A$ and $B_j\subseteq B$ be the sets of points that occur in them, and
$M_j=|A_j|+|B_j|\ge2$. The neighbours in $B$ of a point $x\in A$ are in one component of $D(B)$. So the sets $A_j$ are
disjoint, with union $A\cap N(B)$, and the sets $B_j$ are disjoint, with union $B\cap N(A)$. All points of $A_j$ have the same parity
and those of $B_j$ have the other parity, so $A_j\cap B_j=\emptyset$ and $e_j\le\mu(M_j)$.

Passing from $D(A)$ and $D(B)$ to $D(T)$ adds the edges between $A$ and $B$. Each class joins one component of
$D(A)$ with one of $D(B)$, so $r(T)=r(A)+r(B)+J-t$ for some $t\ge0$. With \eqref{eq:split},
\begin{equation}\label{eq:s}
  s(T)=s(A)+s(B)+\sum_j(M_j-2)+2t .
\end{equation}

Next, $s(A)\ge\sum_js(A_j)$ and $s(B)\ge\sum_js(B_j)$ by Lemma~\ref{lem:super}. Since $B_j\subseteq N(A_j)$ and $A_j\subseteq N(B_j)$, \eqref{eq:X} gives
$X(A_j)\ge e_j-|B_j|$ and $X(B_j)\ge e_j-|A_j|$. Also $r(A_j)\le|A_j|-1$ and $r(B_j)\le|B_j|-1$. So
$s(A_j)+s(B_j)\ge2e_j-3M_j+4$, and as the terms $s(A_i)+s(B_i)$ are nonnegative,
\begin{equation}\label{eq:low}
  s(A)+s(B)\ \ge\ 2e_j-3M_j+4\qquad\text{for every } j.
\end{equation}

Put $u_0=s(A)+s(B)$ and $u_j=u_{j-1}+M_j-2$. All these numbers are at most $s(T)\le L$. By \eqref{eq:low} and $u_{j-1}\ge u_0$, condition (c)
applies to $u_{j-1},M_j,e_j$ and gives $f(u_{j-1})+e_j\le f(u_j)+1$. With the induction hypothesis
for $A$ and $B$, and (a),
\[
  P(T)\le r(A)+r(B)+f(u_0)+\sum_je_j\le r(A)+r(B)+J+f(u_J)=r(T)+t+f(u_J).
\]
Finally $t+f(u_J)\le f(u_J+2t)=f(s(T))$ by (b) and \eqref{eq:s}.
\end{proof}

\begin{remark}\label{rem:least}
For every $L$ there is a least admissible function, which is computed recursively from $f(0)=0$.
Its first values are $0,1,3,4,6,7,9,11,13,14,17$.
\end{remark}

\begin{lemma}\label{lem:f40}
The function $f(u)=2u$ for $0\le u\le27$ and $f(u)=2u+3$ for $28\le u\le40$ is admissible on $\{0,\dots,40\}$.
\end{lemma}

\begin{proof}
For (a), if $a+b\le40$ then at most one of $a,b$ is at least $28$. Condition (b) is clear. For (c) put
$\delta=e-2M+3$ and $v=u+M-2\le40$. The claim is $\delta\le(f(v)-2v)-(f(u)-2u)$. It holds if
$\delta\le0$, since $f(v)-2v$ is nondecreasing in $v$. Let $\delta>0$. The values of $\mu(M)-2M+3$ are at most $0$ for
$2\le M\le14$, and for $M=15,\dots,21$ they are $1,3,2,2,2,3,3$. So $M\ge15$. From $2e+4\le u+3M$ we get
$v\ge2e+2-2M=2M-4+2\delta\ge28$. This also gives $M\le21$, so $\delta\le3$. If $u\ge28$, then $v\ge28+13>40$, which
is impossible. So $u\le27$ and $(f(v)-2v)-(f(u)-2u)=3\ge\delta$.
\end{proof}

\section{The spacing of the eigenvalues forces many pairs}\label{sec:spectral}

Let $n\ge4$, and let $S$ be a connected dominating set of $\FQ_n$ with $k\ge2$ elements. Let $T\subseteq Q_n$ be the set of the $2k$
points that represent elements of $S$.

\begin{lemma}\label{lem:lift}
We have $N(T)=Q_n$, $r(T)\ge2k-4$, $e(T,T)\ge4(k-1)$, and $P(T)$ is even.
\end{lemma}

\begin{proof}
Since $S$ is connected and $k\ge2$, every vertex of $\FQ_n$ has a neighbour in $S$, and edges lift to $Q_n$; so $N(T)=Q_n$. Choose
adjacent $v_0,v_1\in S$. Let $z\in T$ represent $v\in S$. A walk in $S$ from $v$ to $v_0$, extended by the step to $v_1$ if its length is odd,
lifts to a walk in $T$ of even length from $z$ to one of the four points that represent
$v_0$ or $v_1$. Any two points of it that are two steps apart are equal or at distance two. So
$D(T)$ has at most four components. The set $S$ induces at least $k-1$ edges, each edge of $\FQ_n$ has two lifts, and $e(T,T)$ counts each of them
twice. Finally, $\{x,y\}\mapsto\{\bar x,\bar y\}$ is an involution on the pairs counted by $P(T)$; it has no fixed pair, as $x$ and $\bar x$ have distance $n\ne2$.
\end{proof}

\begin{lemma}\label{lem:spec}
Let $\alpha=n-4j$ with an integer $j\ge1$ and $\alpha\ge-2$. Then
\begin{equation}\label{eq:spec}
  4P(T)\ \ge\ 8(\alpha+2)(k-1)-2k\alpha(\alpha+4)-2kn+\frac{(n-\alpha)(n-\alpha-4)\,k^2}{2^{n-2}} .
\end{equation}
\end{lemma}

\begin{proof}
Let $g=\one_T$, and let $h(z)=d_T(z)$ be the image of $g$ under the adjacency matrix of $Q_n$. The characters
$\chi_w(x)=(-1)^{w\cdot x}$ are eigenvectors of this matrix, with eigenvalues $\lambda_w=n-2|w|$. As $g(\bar x)=g(x)$, the coefficient
$\hat g(w)=\sum_xg(x)\chi_w(x)$ vanishes if $|w|$ is odd. For even $|w|$ the numbers $\lambda_w$ and $\alpha$ differ by a multiple of $4$, so
$(\lambda_w-\alpha)(\lambda_w-\alpha-4)\ge0$. By Parseval's identity,
\[
  2^n\Bigl(\sum_zh(z)^2-(2\alpha+4)\sum_zh(z)g(z)+\alpha(\alpha+4)\sum_zg(z)^2\Bigr)
  =\sum_w(\lambda_w-\alpha)(\lambda_w-\alpha-4)\,\hat g(w)^2 .
\]
The right side is at least its term for $w=0$, which is $(n-\alpha)(n-\alpha-4)(2k)^2$. On the left, $\sum h^2$ counts
the triples $(x,y,z)$ with $x,y\in T$ adjacent to $z$. So $\sum h^2=2kn+4P(T)$, because points at distance two have two common neighbours. Moreover
$\sum hg=e(T,T)\ge4(k-1)$ with $2\alpha+4\ge0$, and $\sum g^2=2k$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

\begin{proposition}\label{prop:master}
Let $S$ be a connected dominating set of $\FQ_n$ with $k\ge2$ elements, $n\ge4$, and $\sigma=2(n-2)k-2^n+8$. Then $\sigma\ge0$.
If $f$ is admissible on $\{0,\dots,L\}$ with $L\ge\sigma$, then $P(T)\le2k-4+f(\sigma)$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:lift}, $X(T)=2kn-2^n$ and $r(T)=2k-4+t$ with $t\ge0$. So $s(T)+2t=\sigma$, and $\sigma\ge0$ by
Lemma~\ref{lem:super}; this is \eqref{eq:old}. By Proposition~\ref{prop:pairs} and (b),
$P(T)\le2k-4+t+f(\sigma-2t)\le2k-4+f(\sigma)$.
\end{proof}

A connected dominating set remains one if further vertices are added. So to prove $a(n)\ge K$ it is enough to exclude the size $k=K-1$. (For $n\ge4$ a
single vertex does not dominate, so $k\ge2$.)

\subsection*{The case $n=10$}
Let $k=66$. Then $\sigma=2\cdot8\cdot66-1024+8=40$, and Proposition~\ref{prop:master} with the function of
Lemma~\ref{lem:f40} gives $P(T)\le128+83=211$. Lemma~\ref{lem:spec} with $\alpha=-2$ gives
\[
  4P(T)\ \ge\ 8\cdot66-1320+\frac{12\cdot8\cdot66^2}{256}=841.5 ,
\]
so $P(T)\ge211$, and $P(T)\ge212$ because $P(T)$ is even. This is a contradiction, so $a(10)\ge67$.

\subsection*{The other cases}
Here we take the least admissible function $f$ on $\{0,\dots,624\}$. The data are in
Table~\ref{tab:cases}; in every line the upper bound $2k-4+f(\sigma)$ is smaller than the lower bound from
\eqref{eq:spec}. The values of $f$ were computed by a short program. That the resulting table is admissible is a finite check, which is
carried out in Lean. \qed

\begin{table}[ht]
\centering
\begin{tabular}{rrrrrrr}
\toprule
$n$ & $k$ & $\sigma$ & $f(\sigma)$ & $2k-4+f(\sigma)$ & $\alpha$ & $P(T)\ge$\\
\midrule
$10$ & $66$ & $40$ & $79$ & $207$ & $-2$ & $211$\\
$11$ & $117$ & $66$ & $139$ & $369$ & $-1$ & $406$\\
$12$ & $208$ & $72$ & $155$ & $567$ & $0$ & $594$\\
$14$ & $694$ & $280$ & $751$ & $2135$ & $-2$ & $2175$\\
$15$ & $1284$ & $624$ & $1891$ & $4455$ & $-1$ & $4523$\\
\bottomrule
\end{tabular}
\medskip
\caption{The sizes to be excluded, with the least admissible function $f$. The last column is the bound \eqref{eq:spec}, rounded up.}\label{tab:cases}
\end{table}

\begin{remark}
The method gives the values in Table~\ref{tab:main} and not more. For $n=10$ and $k=67$ we have $\sigma=56$, and \eqref{eq:spec} gives
$P(T)\ge220$, that is, at least $110$ pairs at distance two in $S$, which is $45$ more than $k-2$. A heuristic search found connected sets
$S$ in $\FQ_{10}$, with fewer elements and not dominating, whose preimage $T$ has the same value $X(T)-2(2|S|-4)=56$ and for which the number of pairs exceeds $|S|-2$ by $48$. So this method does not reach
$a(10)\ge68$. For $n\equiv1\pmod4$ we found no improvement of \eqref{eq:old} for any $n\le17$.
\end{remark}

\section{Formal verification}\label{sec:lean}

Theorem~\ref{thm:main}, the values for $n=6,7,8$ in Table~\ref{tab:main} and the bound \eqref{eq:old} are proved in Lean~4 (v4.37.1) with Mathlib,
without \texttt{sorry} and \texttt{native\_decide}. The only axioms are \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The statement file defines \texttt{foldedCube d}, the folded $(d+1)$-cube on the functions \texttt{Fin d → ZMod 2}, the predicate \texttt{IsCDS}, and
\texttt{a n} as the least size of a connected dominating set of \texttt{foldedCube (n-1)}. It states
\begin{center}
\begin{tabular}{ll}
\toprule
Lean name (namespace \texttt{A404241}) & statement\\
\midrule
\texttt{a\_attained} & some connected dominating set has exactly $a(n)$ elements\\
\texttt{counting\_bound} & $2^{n-1}\le(n-2)\,a(n)+4$ for $n\ge4$, that is, \eqref{eq:old}\\
\texttt{le\_a\_6}, \texttt{le\_a\_7}, \texttt{le\_a\_8} & $a(6)\ge8$, $a(7)\ge14$, $a(8)\ge22$\\
\texttt{le\_a\_10}, \texttt{le\_a\_11}, \texttt{le\_a\_12} & $a(10)\ge67$, $a(11)\ge118$, $a(12)\ge209$\\
\texttt{le\_a\_14}, \texttt{le\_a\_15} & $a(14)\ge695$, $a(15)\ge1285$\\
\bottomrule
\end{tabular}
\end{center}
The Lean proof follows the text with these differences. The number $r(T)$ is defined as the rank of the span of the differences
$\one_x-\one_y$ over the pairs $x,y\in T$ at distance two, which avoids the handling of components. The case
$n=10$ uses the same table as the other cases instead of Lemma~\ref{lem:f40}, so that the parity of $P(T)$ is not needed. The bound $e_j\le\mu(M_j)$ is proved
directly for all pairs of sets.  Every size $k<K$ is tested, so the remark on adding vertices is not used.

The upper bounds in Table~\ref{tab:main}, the asymptotic statement, Lemma~\ref{lem:f40} and the values in the OEIS are not formalized here.
Remark~\ref{rem:halves} is not formalized either. The development is at
\begin{center}\url{https://github.com/rmorita-research/folded-cube-domination}.\end{center}
Its commit \texttt{1f53ad5} is registered in the Palomar registry as
\href{https://palomar-registry.org/entry.html?id=PALOMAR-2027-01-04-000001&version=1}{PALOMAR-2027-01-04-000001}, version~1~\cite{palomar}.
Registration is not peer review. The repository also contains an earlier version of this note, without Remark~\ref{rem:halves}.

\section{Related work}

We searched the OEIS, SeqFan, Crossref, zbMATH, Zenodo, GitHub, the Palomar registry, Hexagon and the web on January 3 and 4, 2027, and found no earlier lower bound for $a(n)$ with $n\ge10$ above \eqref{eq:old}, apart from what
the argument of~\cite{dhm} gives (Remark~\ref{rem:halves}).
Such a search cannot rule one out, and we would be grateful for references. The
closest work is that of Lyle~\cite{lyle1,lyle2}, described in the introduction. For the cube $Q_n$, dominating paths and cycles were
studied in~\cite{bhkl,dhm}; the asymptotic value of their length is determined in~\cite{bhkl}. Griggs~\cite{griggs} studies $\gamma_c(Q_n)$ and gives the same asymptotic value. Lower bounds for the ordinary
domination number of $Q_n$ are a different question; see for example~\cite{wuchen}.

\section*{Methodology and use of AI}
The proofs, the programs, the Lean code and the text of this note were produced by an AI agent (Claude Opus~5.6, running in Claude Code) at the
request of the author. The author chose the topic and the approach, has not read the Lean code and does not claim to understand the proofs. No human
has checked the definitions, the proofs or the code. The correctness of Theorem~\ref{thm:main} rests on the Lean kernel.

An earlier version of the proof, a working note and the Lean code without the statement file, was reviewed by two further AI sessions, one of Claude Opus~5.6 (the model that
produced the work) and one of Claude Fable~5.2. Neither found an error in the mathematics or in the Lean statements; their corrections
to the text and the references were applied. The proof was then
rewritten in the shorter form given here, and the statement file was added. Two sessions of the same two models reviewed this note and the statement file
and again found no error in the mathematics or in the Lean statements; their corrections to the text were applied.
After that, Remark~\ref{rem:halves}, the reference to~\cite{dhm} and the registration were added, and the dates of the search were updated. These additions were
reviewed by one further session of each of the two models; neither found an error in the mathematics, and their corrections to the text were applied.
In the search for related work a third model, Claude Sonnet~5.6, collected candidate references, which were then read and assessed by Claude Opus~5.6.

\end{document}